\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{{}^{\top}}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Rot}{Rot}
\DeclareMathOperator{\re}{Re}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\cH}{\mathcal H}
\newcommand{\C}{\mathbb C}
\newcommand{\Fb}{\overline F}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\nF}[1]{\|#1\|_{\mathrm F}}

\title{Certifying Recovery of a Latent State from Encoded Paths\\Without Time Reversibility}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A joint-embedding world model sees only the encoded path $h(z_0),h(z_1),\dots$ of a latent state. We ask which quantities that can be computed from this path certify that the encoder has recovered the state up to a rotation or reflection, for stationary linear dynamics $z_{t+1}=Az_t+w_t$ with normal noise. For time-reversible dynamics a test with two steps is known, and the other case was stated as open. We show that no fixed number of consistency tests of the form $C_k=C_1^k$ for the correlations $C_k$ of the encoded path is enough by itself: for every $K$ there are a damped rotation of the plane and a nonlinear encoder with an exactly normal embedding that passes all tests up to $K$. All steps together are enough for exactly normal embeddings if $A$ is invertible and normal, and for almost every $A$. If $A$ is invertible and its fastest decay rate is less than twice its slowest one, a long enough time gap solves the problem without a further penalty: whitened prediction over this gap with a learned linear predictor has only the recovered state as optima, if the embedding has the dimension of the state. For a given encoder a finite list of path averages and two bounds on the decay rates then bound the distance to recovery. If two independent continuations of a state can be simulated, one step is enough for exactly normal embeddings and every invertible $A$.
\end{abstract}

\section{Introduction}

A joint-embedding world model \cite{lecun} encodes observations and is trained on the encoded path. It is useful to know whether the encoder has recovered the latent state, and the state itself is not observed. In a normal world with linear dynamics one would like a quantity, computable from the encoded path, that vanishes only if the encoder recovers the state up to a rotation. For time-reversible dynamics such a penalty with two steps is given in \cite{fast}, and the non-reversible case is stated there as open.

\paragraph{Results.} Let $C_k$ be the correlation matrix of the encoded path over $k$ steps, and let $A$ be the matrix of the dynamics.
\begin{itemize}
\item \emph{Finitely many consistency tests} $C_k=C_1^k$ are not enough by themselves (Theorem \ref{thm:finite}). For injective encoders joint normality of two consecutive frames is enough (Corollary \ref{cor:inj}).
\item \emph{All steps} are enough for exactly normal embeddings if $A$ is invertible and normal, and for almost every $A$ (Theorem \ref{thm:all}).
\item \emph{A longer time gap} solves the problem if $\max_i|\lambda_i|^2<\min_i|\lambda_i|$ for the eigenvalues of $A$ (Theorem \ref{thm:gap}). The embedding must have the dimension of the state and be whitened, and normality is not needed.
\item \emph{A certificate.} For a given whitened encoder finitely many path averages bound the distance to recovery (Theorem \ref{thm:cert}), under the same condition on the eigenvalues, if bounds for them are known and the correlation of the encoder over the gap is not too small.
\item \emph{Two continuations} of the same state make one step enough (Proposition \ref{prop:two}).
\end{itemize}

\paragraph{Previous work.} For reversible dynamics with positive persistences and embeddings of the same dimension as the state, Theorem \ref{thm:D} and the formula \eqref{eq:rev} are in \cite[Theorem 11 and Lemma 9]{fast}, and so is the fact that nonlinear polynomials of a normal vector are not normal \cite[Lemma 10]{fast}. Theorem \ref{thm:gap} combines the variational principle for Markov operators \cite{vamp} with the spectrum of the transition operator. Its reversible case with an identity predictor is in \cite[Theorem 1]{fast}, and the objective with a learned linear predictor is used there together with the two-step penalty \cite[Corollary 13]{fast}. That work also shows recovery with a finite weight of the penalty. Dense linear predictors in reversible normal worlds are studied in \cite{resolve}, where non-reversible dynamics is named as future work. For independent normal modes, which are reversible, the relation between the loss of whitened prediction and this principle is used in \cite{duan}. Contrastive training with several noisy views identifies nonlinear dynamics up to an affine map without a condition on reversibility, in the limit of many views and if the model can represent the dynamics \cite{muratore}. It is a different objective.

\section{Setting}

Let $z_{t+1}=Az_t+w_t$ with independent $w_t\sim N(0,I-AA\T)$, $z_t\sim N(0,I_n)$ and $\|A\|<1$ for the spectral norm. Every centred stationary linear normal process with a positive definite covariance and positive definite noise has this form after a linear change of coordinates. The dynamics is time-reversible if and only if $A$ is symmetric.

An encoder is a measurable map $h:\R^n\to\R^m$, $m\le n$. It is \emph{whitened} if $\E h=0$ and $\Cov h=I_m$ for $z\sim N(0,I_n)$, and \emph{exactly normal} if $h(z)\sim N(0,I_m)$. It is \emph{linear} if $h(z)=Pz$ almost surely with $PP\T=I_m$. For $m=n$ this is a rotation or a reflection. Let
\[
Tf(z)=\E[f(z_1)\mid z_0=z],\qquad C_k=\E[h(z_k)h(z_0)\T],\qquad A_h=C_1,\qquad D(h)=\E|Th-A_hh|^2 .
\]
The $C_k$ are averages along the encoded path. In general $D(h)$ is not a function of the $C_k$. For symmetric $A$
\begin{equation}\label{eq:rev}
D(h)=\tr C_2-\tr A_h^2 .
\end{equation}

\paragraph{Facts.} For vector functions write $\inner fg=\E[f g\T]$ and $\|f\|^2=\tr\inner ff$. $T$ maps the space $\cH_k$ of Hermite polynomials of degree $k$ to itself, with a norm of at most $\|A\|^k$. The eigenvalues of $T$ on $\cH_k$ are the products of $k$ eigenvalues of $A$. $T$ is compact on the functions of mean zero in $L^2$, injective if $A$ is invertible, and normal if $A$ is. We have $C_k=\inner{T^kh}h$.

A real polynomial $p$ of degree at least 2 in $z$ is not normal: on an open cone $|p(z)|\ge c|z|^2$ for large $|z|$, so $\E e^{tp(z)^2}=\infty$ for every $t>0$.

For a whitened $h$ write $h=Bz+g$ with $g$ of degrees at least 2, and $G=\inner gg$. Then $BB\T+G=I$. With a polar form $B=(I-G)^{1/2}Q$, $QQ\T=I_m$,
\begin{equation}\label{eq:polar}
\E|h(z)-Qz|^2=2\tr\bigl(I-(I-G)^{1/2}\bigr)\le2\tr G=2\|g\|^2 .
\end{equation}

\section{What one step certifies}

\begin{theorem}\label{thm:D}
Let $A$ be invertible and $h$ exactly normal. If $D(h)=0$, then $h$ is linear. For every singular $A$ this fails.
\end{theorem}
\begin{proof}
Let $D(h)=0$, so $Th=A_hh$. If $u\T A_h=0$, then $T(u\cdot h)=0$, so $u\cdot h=0$ and $u=0$ by whitening. So $A_h$ is invertible. The part $h_k$ of degree $k$ satisfies $Th_k=A_hh_k$, hence $\|h_k\|\le\|A_h^{-1}\|\,\|A\|^k\|h_k\|$, and $h_k=0$ for large $k$. So each coordinate of $h$ is a polynomial with a normal law and has degree 1.

Let $A$ be singular. Take a unit vector $u$ with $u\T A=0$. From the normal variable $u\cdot z$ build $n+1$ independent $N(0,1)$ variables by a measurable bijection, and let $h$ consist of $m$ of them. As $u\cdot z_1=u\cdot w_0$ is independent of $z_0$, we have $Th=0$, $A_h=0$ and $D(h)=0$. If $h$ were linear, its first coordinate would be a linear function of $z$ that depends on $u\cdot z$ only, so it would be $\pm u\cdot z$. The other variables would then be functions of it and independent of it, which is impossible.
\end{proof}

\begin{corollary}[Injective encoders]\label{cor:inj}
Let $A$ be invertible, and let $h$ be exactly normal and injective outside a null set. If $(h(z_0),h(z_1))$ is jointly normal, then $h$ is linear.
\end{corollary}
\begin{proof}
As $h$ is injective, $h(z_0)$ and $z_0$ generate the same $\sigma$-algebra up to null sets. So $Th(z_0)=\E[h(z_1)\mid h(z_0)]=A_hh(z_0)$ by joint normality, and $D(h)=0$.
\end{proof}

\begin{theorem}[Error bound]\label{thm:err}
Let $h$ be whitened and $s=\smin(A_h)>\|A\|^2$. Then some $Q$ with $QQ\T=I_m$ has
\[
\E|h(z)-Qz|^2\le\frac{2D(h)}{(s-\|A\|^2)^2} .
\]
Without a lower bound on $s$ no such bound holds: for every $A$ there are exactly normal $h_N$ with $D(h_N)\to0$ whose squared distance to the linear encoders tends to $2m$.
\end{theorem}
\begin{proof}
The parts of degree at least 2 of $Th-A_hh$ give $\sqrt{D(h)}\ge\|A_hg-Tg\|\ge(s-\|A\|^2)\|g\|$. Use \eqref{eq:polar}.

For the second statement let coordinate $i\le m$ of $h_N$ be $\Phi^{-1}(N\Phi(z_i)\bmod1)$ with the distribution function $\Phi$ of $N(0,1)$. This is exactly normal and tends weakly to 0. $T$ is compact, so $D(h_N)\le\|Th_N\|^2\to0$, and $\E[h_Nz\T]\to0$.
\end{proof}

\section{Consistency tests along the path}

If $h$ is linear and $m=n$, then $C_k=A_h^k$ for all $k$. This can be tested on the encoded path.

\begin{theorem}[No fixed number of steps]\label{thm:finite}
For every $K\ge2$ there are $r\in(0,1)$, an angle $\theta$ and a nonlinear exactly normal $h:\R^2\to\R^2$ such that for $A=r\Rot(\theta)$ the matrix $A_h$ is invertible and $C_k=A_h^k$ for $k=1,\dots,K$.
\end{theorem}
\begin{proof}
Identify $\R^2$ with $\C$. Let $\zeta_0$ have the law of $z$ and $\zeta_1=re^{i\theta}\zeta_0+\text{noise}$.

\emph{Family.} Let $q\ge2K+1$ and $h(\zeta)=\zeta\,U(q\arg\zeta)$ with a function $U$ on the circle with values in the $q$-th roots of unity. The number $w=q\arg\zeta$ modulo $2\pi$ is not changed by $h$. So $h$ is a bijection that is a rotation on each of finitely many sectors, and it preserves the law of $\zeta$. It commutes with the rotation by $2\pi/q$, and so does the dynamics. Hence $\E[h(\zeta_k)h(\zeta_0)]=e^{4\pi i/q}\,\E[h(\zeta_k)h(\zeta_0)]=0$. So $C_k$ is the multiplication by $c_k=\frac12\E[h(\zeta_k)\overline{h(\zeta_0)}]$, and $C_k=A_h^k$ means $c_k=c_1^k$.

\emph{Choice of $U$.} Let $\omega_j=2\pi j/q$. For $a\in\C^K$ with $\sum_k|a_k|<\frac12$ let
\[
p_j(a)=\frac1q\Bigl(1+2\re\sum_{k\le K}a_ke^{-ik\omega_j}\Bigr)>0 .
\]
As $q\ge2K+1$, we have $\sum_jp_j=1$ and $\sum_jp_je^{ik\omega_j}=a_k$ for $1\le k\le K$. Let $H$ be a large integer, $\eta=2\pi/H$ and $\theta=\eta/q$. Cut $[0,\eta)$ into consecutive intervals $I_j$ of length $p_j\eta$, and put $U=e^{il\omega_j}$ on $I_j+l\eta$ for $0\le l<H$. For a uniform $w$ on the circle
\begin{equation}\label{eq:U}
\bigl|\E[U(w+k\eta)\overline{U(w)}]-a_k\bigr|\le\frac{2K}H,
\end{equation}
since $U(w+k\eta)\overline{U(w)}=e^{ik\omega_j}$ on $I_j+l\eta$ for $l<H-k$.

\emph{Limit $r\to1$ for fixed $H$.} $T^k$ tends strongly to the composition with the rotation by $k\theta$. The convergence is uniform on the set of these $h$, which is compact in $L^2$, as $U$ depends continuously on $a$ in $L^2$ for $a$ in a compact set. The modulus $|\zeta|^2$ has the mean 2 and is independent of $w$. So $e^{-ik\theta}c_k\to\E[U(w+k\eta)\overline{U(w)}]$ uniformly in $a$.

\emph{Solution.} Fix $a_1=\frac18$ and $a_k=8^{-k}+t_k$ with $t\in\C^{K-1}$, $\sum_k|t_k|\le\frac18$. The map
\[
\Theta(t)=\bigl(e^{-ik\theta}c_k-(e^{-i\theta}c_1)^k\bigr)_{2\le k\le K}
\]
satisfies $|\Theta(t)-t|\le\epsilon$ uniformly, with $\epsilon$ as small as we like for $H$ large and then $r$ near 1. So $t\mapsto t-\Theta(t)$ is continuous and maps a small closed ball around 0 into itself, and by Brouwer's theorem $\Theta$ has a zero there. At this zero $c_k=c_1^k$ for all $k\le K$, and $|c_1|$ is close to $\frac18$. So $A_h$ is invertible. A linear $h$ has $|c_1|=r$, so $h$ is not linear.
\end{proof}

For $K=2$ there is a simple numerical example with $q=3$: let $U=1$ if $\bigl(\frac{3\arg\zeta}{2\pi}\bmod1\bigr)<0.57403069$ and $U=e^{2\pi i/3}$ otherwise, $r=0.7773092$ and $\theta=0.3945509$. Then $c_1=0.30350+0.03004\,i$, and $c_2=c_1^2$ up to rounding errors.

The theorem is about tests of correlations. The encoders in the proof are bijections, so by Corollary \ref{cor:inj} two consecutive frames are not jointly normal, and a test of their joint law would detect this. The encoders also have a small $|A_h|$, and a term that rewards the correlation between $h(z_0)$ and $h(z_1)$ excludes them, by Theorem \ref{thm:gap} with $L=1$, as $\smin(A)=r>r^2$.

\begin{theorem}[All steps]\label{thm:all}
Let $A$ be invertible, $h$ exactly normal and $\tr C_k=\tr A_h^k$ for all $k\ge1$. If $A$ is normal, or if no product of eigenvalues of $A$ equals a product of a different number of eigenvalues, then $h$ is linear. The second condition holds for almost every $A$.
\end{theorem}
\begin{proof}
Let $h_d$ be the part of $h$ of degree $d$. For small $s\in\C$
\[
\sum_{k\ge0}s^k\tr C_k=\sum_{d\ge1}f_d(s),\qquad f_d(s)=\tr\inner{(1-sT)^{-1}h_d}{h_d},
\]
and by assumption this equals $\tr(1-sA_h)^{-1}$, a function with finitely many poles. For $|s|\le R$ and $R\|A\|^d\le\frac12$ the inverse has a norm of at most 2 on $\cH_d$. So both sides are meromorphic in $\C$, and near each point only finitely many $f_d$ are singular.

\emph{Normal $A$.} The left side has at $1/\lambda$ a simple pole with the residue $-\frac1\lambda\|\Pi_\lambda h\|^2$, where $\Pi_\lambda$ is the orthogonal projection onto the eigenspace of $T$ for $\lambda\ne0$. So there is no cancellation, and $\Pi_\lambda h=0$ outside a finite set of $\lambda$. $T$ is compact, normal and injective, so $h$ is a finite sum of eigenfunctions, a polynomial.

\emph{No relation between different degrees.} The spectra of $T$ on different $\cH_d$ are disjoint, so the poles of different $f_d$ cannot cancel. So all but finitely many $f_d$ have no pole. Such an $f_d$ is a rational function without poles that tends to 0 at infinity, as $T$ is invertible on $\cH_d$. So $f_d=0$ and $\|h_d\|^2=f_d(0)=0$, and $h$ is a polynomial.

In both cases each coordinate of $h$ is a polynomial with a normal law and has degree 1. On each ray $\{tA_0:t>0\}$ with invertible $A_0$ a relation between products of $p$ and of $p'\ne p$ given eigenvalues holds for at most one $t$, and there are countably many relations. So almost every $A$ has none.
\end{proof}

So in these cases it is enough to know that the encoded path has the law of a linear normal autoregression of first order. We do not know whether this remains true for the other invertible $A$ if $h$ is not injective. The proof excludes that poles of different degrees cancel. The following example shows that such a cancellation can occur for other $A$. Let $A=\begin{pmatrix}a&b\\0&a^2\end{pmatrix}$, $0<a<1$, $b>0$ small, $\beta=b/(a-a^2)$ and
\[
h=u_1z_1+u_2z_2+\frac e{\sqrt2}(z_1^2-1),\qquad u_1(u_1+\beta u_2)=1,\quad u_2(\beta u_1-u_2)=e^2 .
\]
Real solutions exist for $0<e^2\le(\sqrt{1+\beta^2}-1)/(\sqrt{1+\beta^2}+1)$. Then $\Var h=1$ and $C_k=a^k$ for all $k$: the linear part contributes $a^k-e^2a^{2k}$ and the quadratic part $e^2a^{2k}$. This $h$ is whitened, but it is not normal and not linear. That all steps are not enough for whitened encoders in general is seen more simply with a diagonal $A$ with the entries $a_i$ and $h_i=(z_i^2-1)/\sqrt2$, where $C_k=\mathrm{diag}(a_i^{2k})=C_1^k$.

For singular $A$ all steps are not enough even for exactly normal encoders. The encoder in the proof of Theorem \ref{thm:D} has an encoded path of independent normal vectors.

\section{A longer time gap}

\begin{theorem}\label{thm:gap}
Let $m=n$, $L\ge1$ and $\smin(A^L)>\|A^L\|^2$. Among all whitened $h$ the maximizers of $\nF{C_L(h)}^2$, and also those of $|\det C_L(h)|$, are exactly the maps $h(z)=Qz$ with an orthogonal $Q$. Since
\[
\min_{P\in\R^{n\times n}}\E|h(z_L)-Ph(z_0)|^2=n-\nF{C_L(h)}^2,
\]
these $h$ are the only optima of whitened prediction with a learned linear predictor over $L$ steps. The condition holds for all large $L$ if $\max_i|\lambda_i(A)|^2<\min_i|\lambda_i(A)|$, and otherwise for no $L$.
\end{theorem}
\begin{proof}
Let $J:\R^n\to L^2$, $u\mapsto u\cdot h$, which is an isometry by whitening, and $S=T^L$. Up to transposition $C_L=J^*SJ$. So $\nF{C_L}^2\le\tr(J^*S^*SJ)$ and $\det(C_L)^2\le\det(J^*S^*SJ)$. By the principles of Ky Fan both are at most the sum, respectively the product, of the $n$ largest eigenvalues of $S^*S$ on the functions of mean zero. On degree $k\ge2$ we have $\|S\|^2\le\|A^L\|^{2k}\le\|A^L\|^4<\smin(A^L)^2$. So these $n$ eigenvalues are the squared singular values of $A^L$, which belong to degree 1, with a gap after them. For the determinant, each ordered eigenvalue of $J^*S^*SJ$ is at most the corresponding one of $S^*S$. These are positive, so equality of the products forces equality of each of them and hence of the traces. Equality of the traces forces the range of $J$ to be the space of linear functions, so $h=Qz$. Conversely $C_L(Qz)=QA^LQ\T$ attains both bounds.

The formula for the predictor follows with $P=C_L$ from $\Cov h=I$. By Gelfand's formula $\smin(A^L)^{1/L}\to\min_i|\lambda_i|$ and $\|A^L\|^{1/L}\to\max_i|\lambda_i|$. If $\max_i|\lambda_i|^2\ge\min_i|\lambda_i|$, then $\smin(A^L)\le\min_i|\lambda_i|^L\le\max_i|\lambda_i|^{2L}\le\|A^L\|^2$ for every $L$.
\end{proof}

The condition says that the fastest decay rate $-\log|\lambda_i|$ is less than twice the slowest one.

\begin{theorem}[A certificate]\label{thm:cert}
Let $h$ be whitened, $m\le n$, $L\ge1$, let $A$ be invertible and $C=C_L(h)$ invertible with the eigenvalues $\mu_1,\dots,\mu_m$. Let $\alpha\ge\|A^L\|^2$ and $0<l\le\min_i|\lambda_i(A)|^L$. Put $H_j=\tr C_{jL}-\tr C^j$, and let $\Fb_j$ be the coefficients of
\[
\Fb(x)=\Bigl(1+\frac xl\Bigr)^n\prod_{j\le m}\Bigl(1+\frac x{|\mu_j|}\Bigr).
\]
If $\Fb(\alpha)<2$, then some $Q$ with $QQ\T=I_m$ has
\[
\E|h(z)-Qz|^2\le\frac{2}{2-\Fb(\alpha)}\sum_{j=2}^{n+m}\Fb_j\,|H_j| .
\]
\end{theorem}
\begin{proof}
Let $M=A^L$ and $F(x)=\prod_i\bigl(1-x/\lambda_i(A)^L\bigr)\prod_j(1-x/\mu_j)=\sum_jF_jx^j$. This is a real polynomial. We have $H_0=H_1=0$ and $C_{jL}=BM^jB\T+\inner{T^{jL}g}g$. By the theorem of Cayley and Hamilton $F(M)=0$ and $F(C)=0$. So
\[
\sum_jF_jH_j=\tr\inner{F(T^L)g}g .
\]
Here $F_0=1$ and $|F_j|\le\Fb_j$. On degrees at least 2, $\|T^L\|\le\|M\|^2\le\alpha$, so $\|F(T^L)-1\|\le\Fb(\alpha)-1$, and the right side is at least $(2-\Fb(\alpha))\|g\|^2$. Use \eqref{eq:polar}.
\end{proof}

The assumption $\Fb(\alpha)<2$ implies $\alpha<l$, and so $\max_i|\lambda_i(A)|^2<\min_i|\lambda_i(A)|$. The $H_j$ can be computed from the encoded frames at the times $0,L,\dots,(n+m)L$. About the dynamics only $n$, or an upper bound for it, and the two bounds $\alpha$ and $l$ are needed. For $L=1$ the term $H_2=\tr C_2-\tr A_h^2$ is the formula \eqref{eq:rev}. Without reversibility it is not $D(h)$, but for $m=n$ it still vanishes for every linear $h$, which $\tr C_2-\nF{A_h}^2$ does not.

For $m=n$ all $H_j$ vanish for linear $h$. If $\max_i|\lambda_i|^2<\min_i|\lambda_i|$, then $\Fb(\alpha)<2$ holds for these $h$ and all large $L$ with $\alpha=\|A^L\|^2$ and $l=\min_i|\lambda_i(A)|^L$, since $\alpha/l\to0$. For $m<n$ a linear $h=Pz$ has $H_j=0$ for all $j$ if the row space of $P$ is invariant under $A\T$, but not in general. The bound is then valid but not zero.

\begin{proposition}[Two continuations]\label{prop:two}
Let $h$ be whitened, and let $z_1$ and $z_1'$ be independent given $z_0$, both with the law of the dynamics. Then
\[
\E\langle h(z_1),h(z_1')\rangle-\nF{A_h}^2=D(h)
\]
for every $A$. So for an exactly normal $h$ and an invertible $A$ this vanishes only if $h$ is linear.
\end{proposition}
\begin{proof}
The first term is $\|Th\|^2$, and $D(h)=\|Th\|^2-\nF{A_h}^2$ since $\E[hh\T]=I$ and $\E[Th\,h\T]=A_h$. Use Theorem \ref{thm:D}.
\end{proof}

If $m=n$ or the row space of $P$ is invariant under $A\T$, linear encoders $h=Pz$ have $D(h)=0$.

\section{Numerical checks}

We computed $c_1$ and $c_2$ of the example after Theorem \ref{thm:finite} by a series and by simulation, and tested the inequalities of Theorems \ref{thm:err}, \ref{thm:gap} and \ref{thm:cert} on several thousand random whitened quadratic encoders each, for states of dimension two. No violation was found. The programs are in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/nonreversible-dynamics-certificate}.

\section{Scope}

The results concern population quantities, linear dynamics with normal noise, and exact whitening or exact normality. Nothing was tested in training, and the effect of estimating the $C_k$ from finite paths is not treated. The number of terms in Theorem \ref{thm:cert} grows with the dimension, and the bound can be large. Theorems \ref{thm:gap} and \ref{thm:cert} need the condition on the decay rates. For invertible $A$ outside the two classes of Theorem \ref{thm:all} it is open whether the traces of all $C_k$ are enough for exactly normal encoders, and whether the full law of the encoded path is enough if the encoder is not injective.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}